\documentclass[11pt,letterpaper]{article}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage[margin=1.12in,top=1in,bottom=1.06in,headheight=15pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{newtxtext}
\usepackage{amsmath,amsthm,newtxmath}
\usepackage{microtype,booktabs,xcolor,fancyhdr}
\definecolor{ink}{HTML}{005B68}
\usepackage[colorlinks=true,urlcolor=ink,citecolor=ink,linkcolor=ink,
 pdftitle={Hardness below 12/11 for three-way tensor rank versus geometric border rank},
 pdfauthor={Joshua Nunley},pdfkeywords={tensor rank, geometric border rank, hardness of approximation, parity equations}]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\R}{\mathrm R}
\newcommand{\bR}{\underline{\mathrm R}}
\newcommand{\rk}{\operatorname{rank}}
\newcommand{\spn}{\operatorname{span}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\E}{\mathbb E}
\newcommand{\key}[1]{\par\medskip\noindent\textbf{#1.}\enspace}
\newcommand{\hexid}[1]{\href{https://hexagonmath.org/#1}{Hexagon #1}}
\newcommand{\repo}{https://github.com/joshnunley/tensor-rank-border-rank-hardness}
\newcommand{\module}[1]{\href{\repo/blob/v0.1.0/lean/#1.lean}{\texttt{#1}}}
\allowdisplaybreaks[1]
\title{\vspace{-3em}\LARGE\bfseries Hardness below $12/11$ for three-way tensor rank\\versus geometric border rank}
\author{Joshua Nunley}
\date{\small 21 December 2026, revised 31 December 2026\vspace{-1em}}
\begin{document}
\maketitle
\begin{abstract}
Given a binary three-way tensor and a positive integer $B$, it is NP-hard to distinguish ordinary rank at most $B$ from geometric border rank above $\rho B$, for every fixed rational $1<\rho<12/11$. One deterministic polynomial-time reduction gives the same entries and threshold over every field. The larger gap comes from encoding each parity equation in three coordinates and bounding the dimension of a common subspace through three successive quotients. The third quotient needs only a third as many tests per variable as the first two. Two fixed tables of tests suffice for all characteristics. We prove their existence by recovering hidden entries of a failing table as Boolean values of rational functions and counting integer polynomials. Lean verifies the mathematical transfer from a regular parity promise, including the tables and the passage to Zariski closure.
\end{abstract}
\noindent{\small OpenAI Codex developed the proofs and drafted this paper under the author's direction. Section~\ref{sec:check} describes the work and the limits of verification.}

\section{The gap}
A short decomposition of a tensor certifies an upper bound on its rank. A lower bound that persists under degeneration must also exclude all limits of short decompositions. We ask how far apart these two promises can be while distinguishing them remains NP-hard.

For a field $K$, write $\R_K(T)$ for the least number of simple tensors over $K$ summing to $T$. Write $\bR_K(T)$ for its \emph{geometric border rank}. To test $\bR_K(T)\le l$, extend scalars to an algebraic closure $\overline K$ and take the Zariski closure of the sums of $l$ simple tensors there. Membership means that every polynomial over $\overline K$ vanishing on those sums vanishes on $T$. Zero summands are allowed. In particular, over a finite field the closure is taken after extending scalars.

\begin{theorem}\label{thm:main}
Fix a rational $1<\rho<12/11$. For every field $K$, given a binary three-way tensor $T$ and a positive integer $B$, it is NP-hard to distinguish
\[
       \mathrm{YES}\quad \R_K(T)\le B
       \qquad\qquad
       \mathrm{NO}\quad \bR_K(T)>\rho B .
\]
One deterministic polynomial-time reduction gives the same bits and budget for every $K$.
\end{theorem}

The reduction makes no field queries. On a positive input the output admits an actual decomposition over the ground field. On a negative input even allowing degeneration over the algebraic closure does not close the gap. Since $\bR_K(T)\le\R_K(T)$, each rank separately inherits the same hardness of distinguishing the two thresholds.

The factor compares two classes of inputs. A ratio between the ranks of a single tensor would answer a different question. Here the central difficulty is to extract an assignment on the negative side when the terms of an approximating decomposition may have poles. We recover one subspace from the whole decomposition, then use its dimension to bound the minimum number of violations.

\subsection{Earlier results and the numerical improvement}
Swernofsky~\cite[Theorem 1]{sw} proved hardness for ordinary tensor rank over every field for factors below $1+1/1852$. An ordinary-rank lower bound alone leaves open the possibility of a shorter degeneration. Ganz~\cite[Theorem 1.1]{decision} proved decision hardness for complex border rank on binary tensors.

The closest comparison is the graph construction of Ganz~\cite{graph}. His Theorem~10.3 gives a gap for every fixed rational factor strictly between $1$ and $250/249$, with border cactus rank on the negative side. His Theorem~3.1 identifies both ordinary rank over any field and geometric border rank of those tensors with the number of edges plus the minimum vertex-cover size. Thus the same graph reduction gives the ordinary versus geometric promise over every field. Its two limiting costs in a common normalization are $249/2$ and $125$. Theorem~\ref{thm:main} increases the numerical factor by changing the underlying optimization problem and its dimension costs. We use the one-extra-row method of~\cite[Theorem 4.1]{graph}. We do not establish perturbation bounds like those in~\cite[Theorem 14.6]{graph}.

There are also hardness results under different structural constraints. Ganz~\cite{minimal} treats the minimal border rank of concise cubic-format tensors in every characteristic. His more recent work~\cite[Theorems 9.4 and 10.1]{smooth} includes a clause-count gap and a constant gap for sparse symmetric tensors defining smooth hypersurfaces, with symmetric border rank in the positive case of the latter. Here we use rectangular binary tensors, require ordinary rank in the positive case, and specify the factor. We leave the endpoint $12/11$ open.

\subsection{Where the factor comes from}
Consider $m$ parity equations, with one variable from each of three parts in every equation. Each part has $n$ variables and every variable has $2r$ occurrences, so $m=2rn$. Let $u$ be the minimum number of violations. The following estimate is the core of the reduction.

\begin{proposition}\label{prop:gap}
Let $F\ge1$ and $b\ge1000F$ be integers, and set $h=2^b$, $r=Fh$, $s=7rn$. Two fixed tables suffice to construct, for every such instance, a binary tensor of format $3m\times(s+1)\times s$ satisfying
\begin{equation}\label{eq:sand}
      \frac{11m}{2}+u-6nh\ \le\ \bR_K(T)\ \le\ \R_K(T)\
           \le\ \frac{11m}{2}+u
\end{equation}
over every field $K$. The tables depend only on $F,b$. The occurrences of each variable may be ordered arbitrarily.
\end{proposition}

There are $s=7m/2$ private columns. Beyond this cost, the vectors chosen by an assignment span two dimensions per satisfied equation and three per violation. We recover almost this much dimension from any degeneration. The cost before violations is therefore $7m/2+2m=11m/2$. Near-perfect satisfiability and nearly half the equations violated give limiting costs $11m/2$ and $6m$.

Consider the tests assigned to a single variable. In the first two parts we either choose one bit of a variable or mark it to be assigned at random. The last part only has to account for the cheaper of two choices.
\begin{center}
\begin{tabular}{@{}lcl@{}}
\toprule
Part & Tests per variable & Dimension to recover, up to $2h$ per variable\\
\midrule
First & $3r$ & $2r$ for a choice, $3r$ for a mark\\
Second & $3r$ & The same costs after the first quotient\\
Third & $r$ & At most $r$ violations for the better bit\\
\bottomrule
\end{tabular}
\end{center}
The tests must work after the earlier quotients, even over an extension field. Sections~\ref{sec:bits}--\ref{sec:charge} prove the estimate assuming the table property. Sections~\ref{sec:tables}--\ref{sec:count} construct the tables by counting. Section~\ref{sec:end} finishes the reduction.

\section{One assignment and three independent copies}\label{sec:parity}
We use the regular parity gap stated by Chleb\'ik and Chleb\'ikov\'a~\cite[Definition 1 and Theorem 2]{cc}, who credit H{\aa}stad. For each fixed $0<\epsilon<1/4$ and every sufficiently large fixed integer $r$, take a nonempty list of $m_0$ linear equations modulo two on $n$ bits, with three distinct variables per equation and exactly $r$ occurrences of every variable. If $L(x)$ is the number of violations by $x$, it is NP-hard to distinguish
\[
       \min_x L(x)<\epsilon m_0
       \qquad\text{from}\qquad
       \min_x L(x)>(1/2-\epsilon)m_0 .
\]
In particular $nr=3m_0$. The distinctness within an equation and the freedom to choose the regular degree will both matter.

Make three copies of the variable set. For each equation place its three variables in the three parts in all six orders, keeping its right side. Now $m=6m_0=2nr$, and each copy occurs $2r$ times. Write $V(a,b,c)$ for the violations of three assignments, one per part. Then $V(x,x,x)=6L(x)$. The next identity controls what one gains by allowing independent assignments.

\begin{lemma}\label{lem:polar}
For every $a,b,c$ there is a random single assignment $x$ with
\begin{equation}\label{eq:polar}
                 27\,\E L(x)=V(a,b,c)+\tfrac{21}{2}m_0 .
\end{equation}
\end{lemma}
\begin{proof}
Independently at each variable, choose one of the three roles $a,b,c$ uniformly and take its bit. Independently draw a single triple uniformly from $000,011,101,110$. Use this same triple throughout, flipping each selected bit by the entry corresponding to its role.

In a given equation the three variables are distinct, so there are 27 equally likely role selections. The six that use all roles cancel the flips. Their failures sum to the contribution of the six placements to $V$. In each remaining selection exactly one role occurs an odd number of times. The flip in that role is fair, giving a total of $21/2$ expected failures across those selections. Sum over the equations.
\end{proof}

For example, without the distinctness hypothesis the three role choices within an equation need not be independent. In $x+x+y=0$ with all three assignments zero, the two copies of $x$ cancel and the mixed assignment fails with probability $1/2$. All six placements have zero failures on the given assignments. The two sides of~\eqref{eq:polar} would be $27/2$ and $21/2$.

Take $\epsilon=1/(9F)$ and $r=Fh$, so $nh=3m_0/F$. In the positive case the common assignment gives $u\le 6\epsilon m_0\le nh$. In the negative case every assignment in Lemma~\ref{lem:polar} incurs at least $(1/2-\epsilon)m_0$ violations. Thus
\begin{equation}\label{eq:hard}
 u\ \ge\ 27(1/2-\epsilon)m_0-\tfrac{21}{2}m_0
       =3m_0-27\epsilon m_0=nr-nh .
\end{equation}

\key{A small instance}
Take $x+y+z=0$ and $x+y+z=1$ on the same three variables. Every single assignment fails once. After copying, each placement occurs with both right sides, so every assignment to the nine copies fails six times. Identity~\eqref{eq:polar} becomes $27=6+21$. Here $r=2$ and $m=12$. The construction below gives $42$ columns and a $36\times43\times42$ array. This example illustrates the upper bound. The degree is too small for the table existence estimate. To see why the row conditions alone do not suffice, take $F=2$, $h=1$ and repeat the same test six times, choosing the first side at occurrence one, the second at occurrence two and neither elsewhere. With coefficients $(1,0)$ the tests have rank one. In the four separate blocks of a first-part variable the two sides still have ranks three and four after removing this line. This violates both alternatives of Lemma~\ref{lem:table}, even though each row uses both sides.

\section{The binary tensor}\label{sec:bits}
Each equation gets a separate copy of $K^3$. For a right side of zero use the following vectors, writing the entries in order. For a right side of one, exchange the two vectors in the last row.
\begin{center}
\begin{tabular}{@{}lccc@{}}
\toprule
Position & Bit zero & Bit one & Corresponding edges\\
\midrule
First  & $100$ & $001$ & $01,\ 23$\\
Second & $110$ & $011$ & $02,\ 13$\\
Third  & $010$ & $111$ & $12,\ 03$\\
\bottomrule
\end{tabular}
\end{center}
On the four vertices $0,1,2,3$, direct each edge $ij$ from the smaller to the larger index. In the basis of consecutive edge differences its incidence vector has ones at $i<\ell\le j$. These are precisely the six displayed vectors. With right side zero, the all-zero choice and the three choices with two ones form the four triangles. The other four choices form trees. A triangle has rank two. A tree has rank three by deleting leaves, over every field. Two edges from one pair and any edge from another also form a tree. In particular, the choices for a satisfied equation have rank two and those for a violation have rank three, including in characteristic two.

\subsection{Tests and columns}
Order the $k=2r$ occurrences of each variable. Denote its two candidate vectors at occurrence $i$ by $A_i,B_i$, extended by zero off the corresponding block. The variable uses a table with $k$ columns. A row specifies at each occurrence either $A$, $B$, or neither. Sum the chosen $A_i$ into a vector $a$ and the chosen $B_i$ into a vector $b$. Every row uses both symbols. Since an occurrence receives at most one symbol, $a,b$ are nonzero with disjoint supports.

Use the same $3r$-row table for all variables in the first and second parts and a common $r$-row table for the third. This gives $s=7rn$ pairs $(a_j,b_j)$. Write $g_j=a_j+b_j$. In the other two factors use bases $f_1,\ldots,f_s,z$ and $c_1,\ldots,c_s$, respectively, and form
\begin{equation}\label{eq:tensor}
        T=\sum_{j=1}^s\bigl(g_j\otimes f_j+a_j\otimes z\bigr)\otimes c_j .
\end{equation}
Each entry is zero or one. In column $j$ the only occupied rows are its private row $f_j$ and the shared row $z$. For example, a first-part test choosing $A$ at its first occurrence and $B$ at its second has private vector $100\,001$ and shared vector $100\,000$ on those two blocks. Subtracting the first from the second leaves $000\,00(-1)$.

\subsection{Upper bound}
Use the affine construction of Derksen~\cite[Theorem 2 and Remark 3]{derksen}. The tensors $g_j\otimes c_j$ are linearly independent because each $g_j\ne0$ and the $c_j$ are distinct basis vectors. Fix an assignment and let $\lambda_j$ be the bit of the variable supplying test $j$. Subtract the $s$ simple tensors
\[
        g_j\otimes(f_j+\lambda_j z)\otimes c_j .
\]
The remaining columns have common middle factor $z$ and first vectors $a_j$ or $-b_j$. They lie in the span of the chosen occurrence vectors. By the block calculation that span has dimension $2m$ plus the assignment's violation count. Expanding the remaining matrix in a basis of the span gives the upper bound in~\eqref{eq:sand} upon minimizing.

\section{A common subspace after degeneration}\label{sec:limit}
A different linear combination in each column is allowed. The constraint is that all the combinations lie in the \emph{same} small space.

\begin{lemma}\label{lem:w}
Suppose $a_j,b_j\in K^D$ and $g_j=a_j+b_j\ne0$ for every $j$. If the tensor~\eqref{eq:tensor} has $\bR_K(T)\le l$, there is an extension field with a subspace $W$ satisfying
\[
    \dim W+s\le l,\qquad
    \forall j\ \exists (\lambda_j,\mu_j)\ne(0,0),\quad
                   \lambda_j a_j+\mu_j b_j\in W .
\]
\end{lemma}

For $s>0$ the lemma is a direct consequence of Ganz~\cite[Theorem~4.1, pp.~15--17]{graph}. In his (4.1) take $m=s$, no prescribed columns, $g_j=a_j+b_j$ and $h_j=a_j$. By his (4.3) and (4.5), over $\overline K$ the geometric border rank is $s$ plus the least dimension of a subspace $W$ modulo which each pair $g_j,h_j$ has rank at most one. Since $\spn\{g_j,h_j\}=\spn\{a_j,b_j\}$, this is exactly the dependence required above. We give the direct valuation argument used in the formalization. It avoids specializing the individual summands of a decomposition.

\begin{proof}
For $s=0$ use $W=0$. Otherwise work over $k=\overline K$. As $k$ is infinite, choose a linear functional $x$ with $x(g_j)\ne0$ for all $j$. For an arbitrary tensor of this format, denote by $G_j$ the $D\times s$ matrix of the first $s$ vectors in column $j$. Let $H$ be the $D\times s$ matrix of shared-row vectors and $M$ the $s\times s$ matrix with entries $M_{ij}=x((G_j)_{\cdot i})$. On $T$, the matrix $M$ is diagonal with entries $x(g_j)$.

\key{Specialization}
Take $l$ simple summands with independent indeterminates for all factor entries. In their rational function field write the first factors as columns of $U$, the second as columns of $V$ with last entries $\beta_i$ appended, and the third as rows of $C$. Thus $U,V,C$ have sizes $D\times l$, $s\times l$, $l\times s$. Put $d=xU$. Each $d_i\ne0$. For the generic sum we have
\[
 M=V\diag(d)C,\qquad H=U\diag(\beta)C,\qquad
 G_j=U\diag(C_{\cdot j})V^{\mathsf T}.
\]
The $k$-algebra generated by the entries of this sum admits evaluation at $T$. Indeed a polynomial relation among the generic entries holds on every $l$-term sum over $k$ and therefore on $T$ by the closure hypothesis. Localize at the kernel of evaluation. There is a valuation ring in the rational function field dominating this local ring~\cite{stacks}. Its residue map sends the generic tensor to $T$ over a possible extension of $k$. In particular $\det M$ is a unit. Hence $C$ has rank $s$, so $s\le l$.

\key{Removing poles}
The matrix $A=HM^{-1}$ has entries in the valuation ring, even though the factors of the generic sum can have poles. Set
\[
        R=U\diag(\beta)-AV\diag(d).
\]
Since $RC=0$ and $C$ has rank $s$, we have $\rk R\le l-s$. We construct a $D\times D$ matrix $P$ over the valuation ring with $PR=0$ and residue nullity at most $\rk R$.

If $R=0$ use the identity. Otherwise take a nonzero vector $v$ in its image and choose a nonzero coordinate $v_i$ for which every ratio $v_j/v_i$ lies in the valuation ring. This is possible because a valuation ring totally orders the principal fractional ideals by inclusion. Left multiplication by
\[
                 I-(v/v_i)e_i^{\mathsf T}
\]
kills $v$ and decreases the rank. The displayed matrix has nullity one after reduction because the $i$th coordinate of $v/v_i$ is one. Repeat on the new image until it vanishes, taking $P$ to be the product. Subadditivity of nullity gives the assertion.

\key{A symmetric matrix}
From $PR=0$ we get $PU_{\cdot i}\beta_i=PAV_{\cdot i}d_i$. Since $d_i\ne0$, the second vector in each outer product below is a multiple of the first. Thus the following matrix is symmetric over the rational function field.
\[
 PG_j(PA)^{\mathsf T}
      =\sum_i C_{ij}(PU_{\cdot i})(PAV_{\cdot i})^{\mathsf T} .
\]
The left side is defined over the valuation ring. Its symmetry survives reduction to the residue field. Write $\bar P$ for the residue of $P$. The residues of $G_j$ and $A_{\cdot j}$ are $g_j e_j^{\mathsf T}$ and $a_j/x(g_j)$, respectively. Consequently $(\bar P g_j)(\bar P a_j)^{\mathsf T}$ is symmetric. Its off-diagonal identities say all two-row minors of the pair vanish. Hence $\bar P a_j,\bar P b_j$ are dependent, including when $\bar P g_j=0$. Taking $W=\ker\bar P$ proves the lemma.
\end{proof}

\section{Three successive dimension bounds}\label{sec:charge}
We describe the table property before using it. Here and below, the rank of a family means the dimension of its span.

\begin{lemma}[Universal tables]\label{lem:table}
With $F,b,h,r$ as in Proposition~\ref{prop:gap} and $k=2r$, for each $t\in\{r,3r\}$ there exists a $t\times k$ table over $\{A,B,\varnothing\}$ using both $A$ and $B$ in every row, with the following property.

Over any field give each of $k$ three-dimensional blocks two binary vectors $A_i,B_i$ and up to four binary vectors spanning an old space in that block. Let $S$ be the direct sum of the old spaces. Form the two row sums $a_j,b_j$ as in Section~\ref{sec:bits}. Take arbitrary pairs $(\lambda_j,\mu_j)\ne(0,0)$ and write $U$ for the span of the images of $\lambda_j a_j+\mu_j b_j$ in the quotient by $S$. Then at least one of the following holds.
\begin{enumerate}
\item $\dim U\ge t-2h$.
\item After further quotienting by $U$, at least one of the two families $(A_i)_{i=1}^k,(B_i)_{i=1}^k$ has rank at most $2h$.
\end{enumerate}
\end{lemma}

We prove the lemma in Sections~\ref{sec:tables}--\ref{sec:count}. Apply it in the extension field of Lemma~\ref{lem:w}, using a witnessing coefficient pair for each test. At each stage the old space is a direct sum over equations. There are at most two earlier pairs of binary vectors in a block, so four old generators suffice. A variable's tests are supported on its own occurrence blocks. Hence the space $U$ in the lemma embeds in the current projected witness, even if other vectors of that witness mix different blocks.

For any subspaces $W,S$ the identity
\begin{equation}\label{eq:dim}
       \dim W=\dim(W\cap S)+\dim((W+S)/S)
\end{equation}
allows passage to the quotient by \emph{all} of $S$ once we have bounded $\dim(W\cap S)$. There is no need for $S\subseteq W$.

\key{First part}
For each variable satisfying the first alternative, mark the variable and retain both choices at each occurrence. Its space $U$ is contained in the retained space and in $W$, contributing at least $3r-2h$ dimensions. Otherwise choose one bit as in the second alternative and retain just that side. Its $2r$ vectors are independent, one in each occurrence block. Their span has intersection of dimension at least $2r-2h$ with $U$, by the rank bound after quotienting.

Let $S_1$ be the sum of the retained spaces and $m_1$ the number of equations touching a first mark. Different variables in this part have disjoint occurrence blocks, so the indicated intersections add directly. Each mark adds $r$ to the lower bound and touches $2r$ equations. Hence
\[
             \dim(W\cap S_1)\ge m+\tfrac12m_1-2nh .
\]

\key{Second part}
Pass to the quotient by $S_1$. Either second choice remains nonzero at every occurrence, since the two first edges and either second edge form a tree. Repeat the first-part argument in this quotient. Let $W_1$ be the projected witness, $S_2$ the sum of the new retained spaces there, and $m_2$ the count touching a second mark. Then
\[
             \dim(W_1\cap S_2)\ge m+\tfrac12m_2-2nh .
\]
\key{Third part}
Pass to the quotient by all of $S_2$, writing $W_2$ for the resulting witness.
A block touching either mark is now zero by the same tree property. In every other block the two retained edges span a plane. Of the two third choices, the satisfying one becomes zero and the violating one remains nonzero. For third variable $i$, the smaller side rank is therefore the minimum number $u_i$ of violations on its unmarked occurrences. Each such occurrence fails for exactly one bit, so $u_i\le r$.

The first alternative of Lemma~\ref{lem:table} gives $\dim U\ge r-2h$. In the second, a family of rank at least $u_i$ has rank at most $2h$ after projection by $U$, so $\dim U\ge u_i-2h$ again. These spaces are supported on disjoint blocks, giving $\dim W_2\ge\sum_i u_i-2nh$.

Choose the better third bit for each variable. Assign a common fair bit to all first marks, and an independent fair bit to all second marks. Every equation touching at least one mark fails with probability $1/2$, including those touching two. Thus
\[
       u\le \sum_i u_i+\tfrac12(m_1+m_2),
\]
since the sum of the two counts can only overcount the union. Applying~\eqref{eq:dim} twice and adding the three estimates yields $\dim W\ge 2m+u-6nh$. Lemma~\ref{lem:w} supplies the additional $s$ dimensions and proves the lower bound of~\eqref{eq:sand} subject to the table lemma.

\section{Recovering hidden entries of a failing table}\label{sec:tables}
Fix one test count $t$. There are $3^{tk}$ possible tables. Failure of the dimension alternatives in Lemma~\ref{lem:table} could in principle involve infinitely many coefficient choices in infinitely many fields. We reduce these choices to a bounded number of Boolean words.

\subsection{A rectangle and a basis}
Suppose both alternatives fail for some data and coefficients. Among the test combinations choose a basis modulo $S$. More than $2h$ rows remain outside the basis. In each of them at least one coefficient is nonzero, so we may select $h$ such rows having a common nonzero side, say $\lambda_j\ne0$. The other case interchanges $A,B$. Removing these rows preserves the span of all combinations together with $S$. In the quotient by this span the $A$ family has rank greater than $2h$. Select $h$ occurrences whose $A_i$ are independent there.

Inside the rectangle of selected rows and occurrences, erase each $A$ symbol to $\varnothing$, leaving $B$ visible. Everything outside remains unchanged. Let $M=h^2$. For fixed indices and side there are at most
\begin{equation}\label{eq:visible}
                    3^{tk-M}2^M
\end{equation}
visible tables, since only $B,\varnothing$ can occur inside. Each actual table is recovered from its visible part and the $M$ bits $w_{ji}$ recording which cells were erased. We allow all visible tables in~\eqref{eq:visible}, including those on which the selected basis would fail.

Choose a basis from the old generators and the combinations in the unselected rows for their joint span in the original $D=3k$ coordinates. Append the $h$ selected $A_i$, then complete with coordinate vectors. Write $Q$ for the resulting square matrix. Record the labels of its ordered columns and the position $\pi(i)$ of every selected $A_i$. Treating the $2t$ weights as indeterminates, we can now write $Q$ from the visible table, the labels and the binary block data. In particular no hidden entry appears in $Q$.

\subsection{Recovering the word}
Let $y_j$ be the combination computed in a selected row after erasure. The actual vector is
\[
                   y_j+\lambda_j\sum_{i}w_{ji}A_i ,
\]
where $i$ runs over the selected occurrences. Its coordinates at the appended columns of $Q$ are zero because it lies in the span preceding them. Cramer's rule gives
\begin{equation}\label{eq:cramer}
       w_{ji}=\frac{\det Q[\pi(i)\leftarrow y_j]}{-\lambda_j\det Q}.
\end{equation}
The notation in the numerator means replacement of column $\pi(i)$ by $y_j$. Both factors of the denominator are nonzero at the witness. This explains why the other symbol must stay visible even inside the rectangle. It contributes to $y_j$.

The basis can depend on the field and the weights. Once its labels and the other finite choices are fixed, the right sides of~\eqref{eq:cramer} are ratios of integer polynomials in the weights. We count the different Boolean words they can return, allowing a different field and evaluation point for each word.

\section{Counting over all characteristics}\label{sec:count}
\begin{lemma}[Integral isolation]\label{lem:isolate}
Consider $M$ ratios of integer polynomials in $v$ variables. Suppose every numerator and denominator has degree at most $d$ in each variable and is a sum of at most $2^a$ signed monomials, allowing repetition. Across all fields and all points with nonzero denominators, the number of simultaneous Boolean words is at most
\begin{equation}\label{eq:words}
                    (M(a+2)+2)(Md+1)^v .
\end{equation}
\end{lemma}

\begin{proof}
We adapt Nelson's all-fields zero-pattern argument~\cite[Theorem 2.1]{nelson}. For each attained word $w$, multiply the numerator for each one and the denominator minus the numerator for each zero. Call this polynomial $P_w$. At a witness for $w$, its value is nonzero, whereas every other $P_{w'}$ vanishes.

Two different subsets of the attained words therefore give different subset sums of the $P_w$ as \emph{integer polynomials}. Indeed evaluate both sums at a witness for a word belonging to exactly one subset. Equality over the integers would force equality in its witness field. This test uses just one field at a time.

Each product has at most $2^{M(a+1)}$ signed terms. Summing even $2^M$ such products gives an absolute coefficient bound $2^{M(a+2)}$. There are at most $(Md+1)^v$ coefficient slots in a subset sum and each slot admits at most $2^{M(a+2)+2}$ integer values. If $N$ words occur, there are $2^N$ distinct subset sums, which proves~\eqref{eq:words}.
\end{proof}

For example, the constant ratio $3/1$ realizes the bit one in characteristic two and zero in characteristic three. The two isolating polynomials are $3$ and $-2$. Their four subset sums are distinct over the integers even though they cannot be distinguished over either witness field alone.

In~\eqref{eq:cramer}, every determinant entry is a sum of at most two signed monomials of degree at most one. Expansion gives at most $D!\,2^D\le 2^{D(D+1)}$ signed terms. The extra factor $-\lambda_j$ in the denominator raises the degree bound by one. Thus for each visible table and fixed description we may use the bound $L$ in~\eqref{eq:words} with
\[
            M=h^2,\qquad v=2t,\qquad a=D(D+1),\qquad d=D+1 .
\]

\subsection{All finite choices}
Pad the old data in each block to four binary triples using zeros. Together with $A_i,B_i$ this costs $18k$ bits. The other choices are the side, ordered row indices, ordered occurrence indices, a list of $D$ basis labels and $h$ positions. The label dictionary has $4k$ old vectors, at most $t$ test slots, $k$ chosen-side vectors and $3k$ coordinate vectors. Counting arbitrary functions in place of injections gives at most
\begin{equation}\label{eq:plans}
           C=2^{18k}\cdot 2\cdot t^h k^h (8k+t)^{3k}(3k)^h
\end{equation}
descriptions. There is no need to record the weights or field. By~\eqref{eq:visible} and Lemma~\ref{lem:isolate} the number of tables failing both alternatives is at most $C\,3^{tk-M}2^M L$. A fixed row missing a fixed side has only $2^k$ possibilities. The fraction of failures, including such rows, is at most
\begin{equation}\label{eq:fail}
                  CL(2/3)^M+2t(2/3)^k .
\end{equation}

\begin{proof}[Completion of the proof of Lemma~\ref{lem:table}]
Put $\delta=2b$. The quantities $h,k,t,8k+t,3k+1$ are all at most $20Fh\le 2^\delta$, since $b\ge 1000F$ and $b^2\le2^b=h$ by induction from $b=4$. Consequently
\[
 M(a+2)+2\le 2^{4\delta+2},\qquad Md+1\le2^{3\delta+1}.
\]
Using~\eqref{eq:plans}, we obtain $CL\le 2^E$ with
\[
 E=18k+1+3\delta h+3\delta k+4\delta+2+(3\delta+1)2t.
\]
Substituting $k=2Fh$ and $t\le3Fh$ gives
\[
 2(E+1)\le84Fh+12bh+96bFh+16b+8
           \le216bFh\le h^2 .
\]
Also $2t\le2^{\delta+1}$ and $2(\delta+2)\le k$. For any nonnegative integer $e$,
\[
              2^e(2/3)^{2(e+1)}=\tfrac12(8/9)^{e+1}<\tfrac12 .
\]
Apply this first with $e=E$ and then with $e=\delta+1$. Each summand of~\eqref{eq:fail} is less than one half. A table works for the chosen $t$ over every field. Choosing one for each length proves the lemma and completes Proposition~\ref{prop:gap}.
\end{proof}

\section{Threshold and running time}\label{sec:end}
\begin{proof}[Proof of Theorem~\ref{thm:main}]
Write $\rho=p/q$ with positive integers $q<p$ and $11p<12q$. Set
\[
       F=p+7q+1,\qquad \epsilon=\frac1{9F}.
\]
Then $0<\epsilon<1/4$. Take $b\ge1000F$ large enough that $r=F2^b$ reaches the source degree cutoff at this $\epsilon$. Set $h=2^b$. Choose the two tables before reading any instance. Given the regular parity input, form its six placements and the tensor~\eqref{eq:tensor}, and set $B=11nr+nh>0$.

In the positive case $u\le nh$ gives $\R_K(T)\le B$. In the negative case~\eqref{eq:hard} and~\eqref{eq:sand} give $\bR_K(T)\ge 12nr-7nh$. The strict margin follows from
\[
 q(12nr-7nh)-pB
        =nh\bigl((12q-11p)F-(p+7q)\bigr)\ge nh>0 .
\]
For instance, $\rho=13/12$ gives $F=98$ and equality in the first inequality. Decreasing $F$ by one in this example would lose the strict margin. At $12/11$ this argument gives no gap of the required size.

For the fixed factor the tables are finite constants in the description of a deterministic machine. Number variables in order of first occurrence. Enumerate placements in input order and a fixed permutation order. Use this order also on the occurrences of each copy. An output bit is determined by its equation block, private or shared row, test column and the associated table symbol. Repeated scans of the input and the list of placements suffice even for nonconsecutive variable names. Checking the promised syntax and regularity also takes polynomial time, so malformed inputs can be assigned a fixed output.

There are $6m_0$ blocks and $7rn=21m_0$ tests. The dense representation therefore uses
\[
              18m_0(21m_0+1)(21m_0)
\]
bits for the entries. Since $B\le12nr=36m_0$, the remaining dimensions and budget use $O(\log(m_0+1))$ bits. This proves polynomial time for each fixed factor. The table proof is existential, and the constants are far too large for direct enumeration. We make no claim of efficient table generation as the factor varies.
\end{proof}

\key{Why this construction stops short of the endpoint}
Assign independent fair bits to the variables in the three parts. Each equation fails with probability $1/2$, so $u\le m/2$. The upper bound in Proposition~\ref{prop:gap} therefore gives $\bR_K(T)\le\R_K(T)\le 6m$ on every instance. For any budget $B\ge 11m/2$, including the one above, we have $6m\le (12/11)B$. Thus the strict negative promise at $12/11$ is empty for these tensors and budgets, even if the loss in the lower bound could be eliminated.

\key{Corollary for border cactus rank}
Fix a rational $1<\rho<12/11$. For every field $K$, each output $(T,B)$ of the reduction in Theorem~\ref{thm:main} on a negative parity instance satisfies the stronger conclusion that the border cactus rank of $T$ over $\overline K$ exceeds $\rho B$.

We use the conventions of Ganz~\cite[Definition~2.1, p.~8]{graph}. Over $\overline K$ the cactus rank of a nonzero tensor is the least length of a finite subscheme of the Segre variety whose linear span contains the corresponding projective point. The span is cut out by the linear forms vanishing on the entire scheme, including its nonreduced structure. The zero tensor has cactus rank zero. To define border cactus rank at most $l$, take the Zariski closure of the locus of cactus rank at most $l$ in the affine tensor space.

To prove the corollary, take $s$ private columns and no prescribed columns in Ganz~\cite[Theorem~4.1, (4.1) and (4.5)]{graph}, with $g_j=a_j+b_j$ and $h_j=a_j$. For each $j$ the supports of $a_j,b_j$ are nonempty and disjoint, so $g_j\ne0$ in every characteristic. His theorem equates border cactus rank and geometric border rank for tensors of this form. The strict lower bound therefore transfers to border cactus rank. The positive case still uses the ordinary decomposition over $K$.

\section{Verification and contributions}\label{sec:check}
The \href{\repo/tree/v0.1.0}{public v0.1.0 repository}~\cite{companion} contains the earlier preprint and the Lean proofs for the transfer from regular parity to ordinary rank versus geometric border rank. That transfer is unchanged. The border cactus corollary in Section~\ref{sec:end} is a written consequence of Ganz's theorem, outside the scope of both v0.1.0 and the Lean verification. The \href{\repo/blob/v0.1.0/VERIFY.md}{verification guide} gives commands and the dependency record. The following links point to that version. The namespace is \texttt{BorderGap}.

\begin{center}
\small
\begin{tabular}{@{}p{.35\linewidth}p{.60\linewidth}@{}}
\toprule
Argument & Where to inspect it\\
\midrule
Theorem~\ref{thm:main}, transfer &
\module{Reduction} gives \texttt{below\_twelve\_elevenths} and \texttt{GivesGap}. \module{Threshold} gives the strict margin.\\[3pt]
Rank and output conventions &
\module{Promises} defines \texttt{ordinary}, \texttt{geometric} and \texttt{writeBits}. See \module{Generic} for polynomial vanishing.\\[3pt]
Lemma~\ref{lem:polar} &
\module{Six} and \module{Polarization} count placements and sum over all choices and the four flips.\\[3pt]
Proposition~\ref{prop:gap}, upper bound &
\module{Triangle}, \module{Upper} and \module{BinaryInput} construct the short sum.\\[3pt]
Lemma~\ref{lem:w} &
\module{Pivot}, \module{Closure} and \module{CommonSpace} allow a residue extension.\\[3pt]
Proposition~\ref{prop:gap}, lower bound &
\module{Stage} and \module{ThreeParts} give the quotient estimates. \module{Install} combines the tables with the estimates in \texttt{list\_gap}.\\[3pt]
Lemma~\ref{lem:table} &
\module{BadChart} covers every failure. \module{Recover} and \module{ChartCount} bound the hidden words. See \module{FiniteLists} and \module{ListSizes} for existence.\\[3pt]
Lemma~\ref{lem:isolate} &
\module{Isolation} separates subset sums. \module{BinaryLabels} gives the Boolean count.\\
\bottomrule
\end{tabular}
\end{center}

For the given $p,q$ and any lower cutoff on the degree, the Lean result chooses the degree and the tables before the instance, occurrence orderings and field. The source predicates allow equality, so the strict published promises suffice. The statement gives existence and permits every ordering. The formal array indexes the middle factor first, then the column, then the block coordinate. On the negative side every admissible length $l$ after geometric closure satisfies $pB<ql$.

With $D_0=9F$, the two source predicates from \module{Polarization} unfold to
\[
   \exists x,\ D_0 L(x)\le m_0
     \qquad\text{and}\qquad
   \forall x,\ D_0 m_0\le 2D_0 L(x)+2m_0 .
\]
These comparisons are in the natural numbers. The parity equations use bits regardless of the field of the tensor.

The external hardness theorem of Section~\ref{sec:parity} and the Turing-machine running-time argument of Section~\ref{sec:end} are outside Lean. The accompanying Python programs check small examples, including the conflicting equations of Section~\ref{sec:parity}. No proof relies on those experiments.

\key{Contributions and use of AI}
Joshua Nunley directed the research program, prioritized the question and requested formal verification. OpenAI Codex (GPT-6) contributed substantially to the mathematics, developed the arguments from earlier AI-assisted parity and tensor drafts, prepared the Lean proofs and computational checks, consulted sources and wrote the exposition. The \href{\repo/blob/v0.1.0/AI_USE.md}{companion disclosure} gives further details. Automated checks and AI review do not establish independent human verification or peer review.

\end{document}